\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{float}
\usepackage{xcolor}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage[colorlinks,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,
 pdfauthor={D\'aniel Varga},
 pdftitle={Nearly matching bounds for the weighting method in the chessboard piercing problem}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Wstar}{W^{*}}
\newcommand{\pfrac}{p^{*}_{n}}
\newcommand{\code}[1]{\texttt{#1}}
\DeclareMathOperator{\atan}{arctan}
\DeclareMathOperator{\atanh}{artanh}

\title[Nearly matching bounds for piercing the chessboard]{Nearly matching bounds for the weighting method\\ in the chessboard piercing problem}
\author{D\'aniel Varga}
\address{HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Budapest}
\thanks{Supported by grant NKFIH-153165 and by the Ministry of Innovation and Technology
\mbox{NRDI Office} within the framework of the Artificial Intelligence National Laboratory
\mbox{(RRF-2.3.1-21-2022-00004)}.}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $p_n$ be the least number of lines that meet the interior of every cell of the $n\times n$
chessboard. The best known lower bounds for $\liminf p_n/n$ come from a weighting method, which is
a continuous linear program. We show that this method cannot prove more than
$\liminf p_n/n\ge U$, where
\[
 U=2-\sqrt2\,\log(1+\sqrt2)\approx0.7535495 ,
\]
and that it does prove $\liminf p_n/n\ge U-4.2\cdot10^{-6}$. The first statement has a short
analytic proof; the second is computer-assisted.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The problem}
Let $B_n=[0,n]^2$ be the $n\times n$ chessboard. Its \emph{cells} are the open unit squares
$(i-1,i)\times(j-1,j)$, $1\le i,j\le n$. A line \emph{pierces} a cell if it meets it, and a
family of lines pierces the board if every cell is pierced by one of its lines. Let $p_n$ be the
least size of a family that pierces the board. Determining $p_n$ is Keller's Problem
E2862~\cite{Keller}.

Ackerman and Pinchasi~\cite{AP} proved $p_n\ge\lceil 2n/3\rceil$. Ambrus, B\'ar\'any, Frankl and
Varga~\cite{ABFV} proved $p_n\le n-1$ for $n\ge3$ and $p_n>0.7n$ for large $n$, and conjectured
that $p_n=n-1$ for every $n\ge3$. Alkauskas~\cite{Alk} proved $p_n\ge n-1$ for families of lines
whose slopes all lie in $(-\infty,-1]\cup(0,1]$. For unrestricted lines the best previously known bound is due to
Mati\'c and Radoi\v{c}i\'c~\cite{MR}:
\[
 \liminf_{n\to\infty}\frac{p_n}{n}\ \ge\ 0.7520517 .
\]

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_dual.pdf}
\caption{The dual witness of Theorem~\ref{thm:dual}. Left: the lines $\ell_\theta$ are the lines of
a segment of length $1$ that slides with its two ends on the diagonals of $Q$ (seven positions are
shown), and of its mirror images. Inside $Q$ a line is drawn thicker where its weight $q(\theta)$ is
larger. Right: write $c=|\sin\theta|+|\cos\theta|$. The segment has measure $c$ with respect to
$|\dd x|+|\dd y|$, an admissible $W$ has $\int W\,\dd s\le1/c$ on a line of this direction, and
$q(\theta)=\tfrac14(c-1/c)$. The four quarter turns together give
$U=\int_0^{\pi/2}(c-1/c)\,\dd\theta$, the area between the two curves.}
\label{fig:dual}
\end{figure}

\subsection{The weighting method}
The bounds of \cite{ABFV} and \cite{MR} rest on the same idea. Let $Q=[-\tfrac12,\tfrac12]^2$.
For a line $\ell$ let $\gamma$ be the measure on $\ell$ with $\dd\gamma=|\dd x|+|\dd y|$; if $\ell$ has
direction $(\cos\varphi,\sin\varphi)$, this is $|\cos\varphi|+|\sin\varphi|$ times arclength.
Throughout, \emph{measurable} means Borel measurable, so that the restriction of a measurable
function to any line is measurable. For a measurable $W\colon Q\to[0,\infty]$ the \emph{load} of
the line $\ell$ is
\[
 L_W(\ell)=\int_{\ell\cap Q}W\,\dd\gamma .
\]
We call $W$ \emph{admissible} if $L_W(\ell)\le1$ for every line $\ell$, and put
\[
 \Gamma=\sup\Big\{\int_Q W\,\dd x\,\dd y\ :\ W \text{ admissible}\Big\}.
\]
The measure $\gamma$ appears because a line that crosses the board, scaled to $Q$, pierces about
$n\,\gamma(\ell\cap Q)$ cells. Theorem~1.1 of \cite{MR} states, after a translation of the square:
if $W$ is a polynomial, $W\ge0$ on $Q$, $\int_QW=\alpha$ and $L_W(\ell)\le\beta$ for every line
$\ell$, then $\liminf p_n/n\ge\alpha/\beta$. Lemma~7 of \cite{ABFV} is the analogous
statement for Lipschitz functions, on the square $[-1,1]^2$ and with the corresponding normalisation. So every
admissible polynomial $W$ gives $\liminf p_n/n\ge\int_QW$. The bound $0.7n$ of \cite{ABFV} uses an
explicit Lipschitz function, and the bound of \cite{MR} a polynomial of degree $28$.

How far can this method go? Theorem~9 of \cite{ABFV} shows that it cannot give a lower bound larger
than $0.925n$. We determine its limit up to an error of $4.2\cdot10^{-6}$.

\subsection{Results}
The problem that defines $\Gamma$ is a linear program in infinitely many variables. We give a
feasible point of its dual and a feasible point of the program itself whose values almost agree.

\begin{theorem}[Dual witness]\label{thm:dual}
For $0\le\theta<2\pi$ let
\[
 \ell_\theta=\big\{(x,y)\ :\ x\sin\theta+y\cos\theta=\tfrac12\cos2\theta\big\},\qquad
 q(\theta)=\frac{|\sin2\theta|}{4\,(|\sin\theta|+|\cos\theta|)} .
\]
Then every measurable $W\colon Q\to[0,\infty]$ satisfies
\begin{equation}\label{eq:identity}
 \int_Q W\,\dd x\,\dd y=\int_0^{2\pi}q(\theta)\,L_W(\ell_\theta)\,\dd\theta .
\end{equation}
Consequently
\[
 \Gamma\ \le\ \int_0^{2\pi}q(\theta)\,\dd\theta\ =\ U:=2-\sqrt2\,\log(1+\sqrt2)=0.7535495\ldots .
\]
\end{theorem}

\begin{theorem}[Primal witness]\label{thm:primal}
The function $\Wstar$ defined in Section~\ref{sec:primal} is admissible and
$\int_Q\Wstar>U-4.2\cdot10^{-6}$. Consequently $\Gamma>U-4.2\cdot10^{-6}$.
\end{theorem}

The weight functions used so far are a Lipschitz function in \cite{ABFV} and polynomials in
\cite{MR}. The function $\Wstar$ is of a different kind. It is the sum of two terms. The first is a
constant times $\Phi^{-1/2}$ on the set $\{\Phi>0\}$ and $0$ elsewhere, where $\Phi$ is a quadratic
polynomial in $|x|$ and $|y|$. The set $\{\Phi=0\}$ consists of four arcs of hyperbolas; each arc
joins the midpoints of two adjacent edges of $Q$ and is tangent to both edges, and $\Phi>0$ on the
side of the centre. So $\Wstar$ is unbounded, with an inverse square root singularity along the
arcs: it belongs to $L^p(Q)$ for $p<2$ but not to $L^2(Q)$. The second term is continuous, invariant
under the eight symmetries of the square, and a polynomial of degree $10$ on each of the eight
triangles into which the axes and the diagonals cut $Q$. Functions of this form make up a family
with $68$ parameters: one that fixes the hyperbolas, the constant in front of the first term, and
the $66$ coefficients of the polynomial. A singularity at the midpoints of the edges is natural
here: a function that is continuous up to the boundary cannot have $\int_QW=U$
(Remark~\ref{rem:form}), and the polynomial of degree $28$ of \cite{MR} stays $1.5\cdot10^{-3}$
below $U$.

Figure~\ref{fig:dual} explains the dual witness and the number $U$, and Figure~\ref{fig:primal}
shows the primal witness.

The \emph{fractional piercing number} $\pfrac$ of the board is the least total weight of a
nonnegative weighting of lines in which, for every cell, the lines piercing it have total weight
at least $1$ (Section~\ref{sec:fractional}). Clearly $\pfrac\le p_n$, and the weighting method is a
bound for $\pfrac$.

\begin{theorem}\label{thm:fractional}
$\displaystyle\lim_{n\to\infty}\frac{\pfrac}{n}=\Gamma$.
\end{theorem}

\begin{corollary}\label{cor:main}
\[
 \liminf_{n\to\infty}\frac{p_n}{n}\ \ge\ \lim_{n\to\infty}\frac{\pfrac}{n}=\Gamma
 \in\big[\,U-4.2\cdot10^{-6},\ U\,\big].
\]
\end{corollary}

So the lower bound for $\liminf p_n/n$ improves from $0.7520517$ to $U-4.2\cdot10^{-6}>0.7535453$,
and no argument that bounds the fractional piercing number, in particular no choice of $W$ in the
weighting method, can prove more than $\liminf p_n/n\ge U$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_primal.pdf}
\caption{The primal witness $\Wstar$ of Theorem~\ref{thm:primal}. Left: $\Wstar$ on $Q$. It is
unbounded along four arcs of hyperbolas that join the midpoints of adjacent edges; values above
$2.5$ are drawn as $2.5$. Right: $\Wstar$ along the three segments of length $\tfrac12$ marked on
the left: from the centre to the midpoint of the top edge (A), from the centre along a diagonal to
a corner (B), and parallel to the top edge at distance $0.01$ from it, from $x=0$ to the right edge
(C). A curve leaves the plot where the segment meets an arc and $\Wstar$ tends to infinity; behind
the arc only the polynomial term remains.}
\label{fig:primal}
\end{figure}

\subsection{Status of the proofs}
Theorem~\ref{thm:dual} has a short proof by a change of variables (Section~\ref{sec:dual}).
Theorem~\ref{thm:fractional} is elementary (Section~\ref{sec:fractional}).
Theorem~\ref{thm:primal} is computer-assisted: the loads of $\Wstar$ are elementary functions of the
line (Section~\ref{sec:closed}), and a program bounds them on all lines with outward rounded
interval arithmetic (Section~\ref{sec:computation}). The correctness of the program itself has not
been verified formally.

Sections~1--\ref{sec:primal} are meant to be read. Sections~\ref{sec:closed}
and~\ref{sec:computation} and the appendix are documentation: they specify the computation
precisely enough for a reader, human or AI agent, to check or reimplement it.

\subsection{What remains open}
We do not know whether $\Gamma=U$.

\begin{conjecture}\label{conj:sharp}
$\Gamma=2-\sqrt2\,\log(1+\sqrt2)$; that is, the dual witness of Theorem~\ref{thm:dual} is optimal.
\end{conjecture}

The conjecture $p_n=n-1$ of \cite{ABFV} is not affected by our results. Corollary~\ref{cor:main}
shows that it cannot be approached through the fractional piercing number, and the dual witness
does not give a piercing family (Remark~\ref{rem:rounding}).

\section{The weighting method and the fractional piercing number}\label{sec:fractional}

\subsection{Conventions}
For a unit vector $e=(e_1,e_2)$ and $t\in\RR$ let $\ell_{e,t}=\{p\in\RR^2:p\cdot e=t\}$ and
$c_e=|e_1|+|e_2|\in[1,\sqrt2]$. On $\ell_{e,t}$ the measure $\gamma$ is $c_e$ times arclength. For a
measurable $f\colon\RR^2\to[0,\infty]$ we write $L_f(\ell)=\int_\ell f\,\dd\gamma$; for a function on
$Q$, extended by $0$, this agrees with the load defined in the introduction. We use four simple
facts.
\begin{enumerate}
\item[(F1)] $\gamma(\ell\cap Q)\le2$ for every line $\ell$.
\item[(F2)] If $W$ is admissible, then $\int_QW\le1$: integrate the loads of the horizontal lines
over $y$. In particular $\Gamma\le1$ and $W$ is integrable.
\item[(F3)] If $\rho$ is a probability density on $\RR^2$, then
$L_{f*\rho}(\ell)=\int\rho(v)\,L_f(\ell-v)\,\dd v$, by Tonelli's theorem.
\item[(F4)] If $a>0$ and $f_a(p)=a\,f(ap)$, then $L_{f_a}(\ell)=L_f(a\ell)$ and
$\int f_a=a^{-1}\int f$.
\end{enumerate}

\begin{lemma}\label{lem:poly}
For every $\varepsilon>0$ there is a polynomial $V$ with $V\ge0$ on $Q$, $L_V(\ell)\le1$ for every
line $\ell$, and $\int_QV\ge\Gamma-\varepsilon$. Here $L_V$ is the load of the restriction of $V$ to
$Q$.
\end{lemma}

\begin{proof}
Let $W$ be admissible, extended by $0$ outside $Q$, and let $\rho_\delta$ be a smooth probability
density supported in the disc of radius $\delta$. By (F3), $f=W*\rho_\delta$ satisfies
$L_f(\ell)\le1$ for every line. It is smooth, nonnegative, and supported in $aQ$ with
$a=1+2\delta$. By (F4) the function $f_a$ is supported in $Q$, has $L_{f_a}(\ell)\le1$ for every
line, and $\int_Qf_a=a^{-1}\int_QW$. Let $V_0$ be a Bernstein polynomial of $f_a$ on $Q$ with
$|V_0-f_a|\le\eta$ on $Q$; it is nonnegative on $Q$ because $f_a$ is. By (F1) its loads are at most
$1+2\eta$, and $\int_QV_0\ge a^{-1}\int_QW-\eta$. Take $V=V_0/(1+2\eta)$ and let $\delta$ and $\eta$
tend to $0$.
\end{proof}

Together with Theorem~1.1 of \cite{MR} the lemma gives $\liminf p_n/n\ge\Gamma$. Theorem
\ref{thm:fractional} is a little stronger.

\subsection{The fractional piercing number}
Scale the board to $Q$, so that the cells are open squares of side $1/n$. Let $\pfrac$ be the minimum
of $\sum_\ell\rho(\ell)$ over all functions $\rho\ge0$ on the set of lines, with finite support, such
that $\sum_{\ell\text{ pierces }C}\rho(\ell)\ge1$ for every cell $C$. A piercing family is such a
function with values in $\{0,1\}$, so $\pfrac\le p_n$. Only the set of cells pierced by a line
matters, and there are finitely many such sets, so this is a finite linear program. By duality,
\begin{equation}\label{eq:lpdual}
 \pfrac=\max\Big\{\sum_C w_C\ :\ w_C\ge0,\ \ \sum_{C\text{ pierced by }\ell}w_C\le1
 \text{ for every line }\ell\Big\}.
\end{equation}
These are the programs (LPc) and (LPd) of \cite{ABFV}.

\begin{proof}[Proof of Theorem~\ref{thm:fractional}]
\emph{Lower bound.} Let $V$ be a polynomial as in Lemma~\ref{lem:poly}, and let $M_V$ and
$\Lambda_V$ be bounds for $V$ and for $|\partial_xV|$, $|\partial_yV|$ on $Q$. Let $w_C$ be the mean
of $V$ over the cell $C$. Lemma~2.1 of \cite{MR} states that
$\sum_{C\text{ pierced by }\ell}w_C\le n\,L_V(\ell)+3M_V+8\Lambda_V$ for every line $\ell$. Hence
$w/(n+3M_V+8\Lambda_V)$ is feasible in \eqref{eq:lpdual}. Since $\sum_Cw_C=n^2\int_QV$,
\[
 \pfrac\ \ge\ \frac{n^2\int_QV}{n+3M_V+8\Lambda_V},\qquad\text{so}\qquad
 \liminf_{n\to\infty}\frac{\pfrac}{n}\ge\int_QV\ge\Gamma-\varepsilon .
\]

\emph{Upper bound.} Let $w$ be optimal in \eqref{eq:lpdual} and put
$f=n\sum_Cw_C\mathbf 1_C$, so that $\int f=\pfrac/n$. Fix a unit vector $e$. A cell $C$ with centre
$z_C$ is pierced by $\ell_{e,t}$ exactly if $t$ lies in the open interval $I_C$ of length $c_e/n$
centred at $z_C\cdot e$. Let $a_C(t)=n\,\gamma(\ell_{e,t}\cap C)$. Then $0\le a_C\le2$, $a_C$
vanishes outside the closure of $I_C$, and
\[
 \int_{\RR}a_C(t)\,\dd t=n\,c_e\cdot\operatorname{area}(C)=\frac{c_e}{n}=|I_C| .
\]
The load of $f$ and the constraint of \eqref{eq:lpdual} on the line $\ell_{e,t}$ are
\[
 A(t):=L_f(\ell_{e,t})=\sum_Cw_C\,a_C(t),\qquad D(t):=\sum_Cw_C\,\mathbf 1_{I_C}(t)\le1 .
\]
They differ pointwise, but each $a_C-\mathbf 1_{I_C}$ has integral $0$ and lives on an interval of
length $c_e/n$, so the difference disappears after averaging over $t$ on a scale larger than $1/n$.

Let $\rho$ be a smooth radial probability density supported in the unit disc, let
$\bar\rho$ be the density of the first coordinate under $\rho$, and let $\Lambda$ be a Lipschitz
constant of $\bar\rho$. For $\delta>0$ put $\rho_\delta(p)=\delta^{-2}\rho(p/\delta)$; the
projection of $\rho_\delta$ to any direction has density
$\bar\rho_\delta(s)=\delta^{-1}\bar\rho(s/\delta)$, which is supported in $[-\delta,\delta]$ and
has Lipschitz constant $\Lambda/\delta^2$. By (F3), with $F=f*\rho_\delta$,
\[
 L_F(\ell_{e,t})=(A*\bar\rho_\delta)(t)
 =(D*\bar\rho_\delta)(t)+\sum_Cw_C\int\bar\rho_\delta(t-\tau)\big(a_C(\tau)-\mathbf 1_{I_C}(\tau)\big)\dd\tau .
\]
The first term is at most $1$. In the sum, the term of $C$ vanishes unless the closure of $I_C$ meets
$[t-\delta,t+\delta]$, and since $\int(a_C-\mathbf 1_{I_C})=0$ and $\int|a_C-\mathbf 1_{I_C}|\le2c_e/n$ its
absolute value is at most
\[
 w_C\cdot\frac{\Lambda}{\delta^2}\cdot\frac{c_e}{n}\cdot\frac{2c_e}{n} .
\]
The cells whose term does not vanish have $|z_C\cdot e-t|\le\delta+c_e/(2n)$. Each of them is pierced
by one of the lines $\ell_{e,t_r}$, $t_r=t+r\,c_e/(2n)$, $|r|\le2\delta n/c_e+2$, so by the
constraints of \eqref{eq:lpdual} their total weight is at most $4\delta n/c_e+5$. Therefore, for
$\delta n\ge1$,
\[
 L_F(\ell_{e,t})\ \le\ 1+\Big(\frac{4\delta n}{c_e}+5\Big)\frac{2\Lambda c_e^2}{\delta^2n^2}
 \ \le\ 1+\frac{32\Lambda}{\delta n}
\]
for every line. The function $F$ is smooth, nonnegative, and supported in $aQ$, $a=1+2\delta$. By
(F4), $F_a/(1+32\Lambda/(\delta n))$ restricted to $Q$ is admissible, and its integral is
$\pfrac/\big(n\,a\,(1+32\Lambda/(\delta n))\big)$. With $\delta=n^{-1/2}$ this gives
\[
 \frac{\pfrac}{n}\ \le\ \Gamma\,\big(1+2n^{-1/2}\big)\big(1+32\Lambda n^{-1/2}\big). \qedhere
\]
\end{proof}

\section{The dual witness}\label{sec:dual}

In this section we prove Theorem~\ref{thm:dual}. Put
\[
 e_\theta=(\sin\theta,\cos\theta),\qquad e'_\theta=(\cos\theta,-\sin\theta),\qquad
 r_\theta=\tfrac12\cos2\theta,\qquad c_\theta=|\sin\theta|+|\cos\theta| ,
\]
so that $\ell_\theta=\{p:p\cdot e_\theta=r_\theta\}$, the vector $e'_\theta$ is a unit vector along
$\ell_\theta$, $\gamma$ is $c_\theta$ times arclength on $\ell_\theta$, and
$q(\theta)=|\sin2\theta|/(4c_\theta)$. For a point $p=(x,y)$ let
\[
 g_p(\theta)=p\cdot e_\theta-r_\theta=x\sin\theta+y\cos\theta-\tfrac12\cos2\theta ,
\]
so that $p\in\ell_\theta$ exactly if $g_p(\theta)=0$.

\begin{lemma}\label{lem:roots}
Let $p=(x,y)$ be an interior point of $Q$. Then $g_p$ has exactly four zeros
$\theta_1<\theta_2<\theta_3<\theta_4$ in $[0,2\pi)$, one in each of the open intervals
$\big((j-1)\tfrac\pi2,\,j\tfrac\pi2\big)$. At each of them $g_p'(\theta_j)\ne0$, and
$g_p'(\theta_j)$ has the same sign as $\sin2\theta_j$.
\end{lemma}

\begin{proof}
The values of $g_p$ at $0,\tfrac\pi2,\pi,\tfrac{3\pi}2$ are $y-\tfrac12$, $x+\tfrac12$,
$-y-\tfrac12$, $-x+\tfrac12$, with signs $-,+,-,+$. So $g_p$ has a zero in each of the four open
intervals. With $z=e^{i\theta}$,
\begin{equation}\label{eq:quartic}
 -4z^2g_p(\theta)=P(z):=z^4-2(y-ix)z^3-2(y+ix)z+1 .
\end{equation}
The polynomial $P$ has degree $4$ and four distinct roots $e^{i\theta_j}$, so these are all its
roots and they are simple. Differentiating \eqref{eq:quartic} along the unit circle at a root gives
\begin{equation}\label{eq:pprime}
 P'(z_j)=4i\,z_j\,g_p'(\theta_j),\qquad z_j=e^{i\theta_j},
\end{equation}
so $g_p'(\theta_j)\ne0$ and $g_p$ has no further zeros. On the $j$-th interval $g_p$ changes sign
once, from $-$ to $+$ for $j=1,3$ and from $+$ to $-$ for $j=2,4$, and $\sin2\theta$ is positive for
$j=1,3$ and negative for $j=2,4$.
\end{proof}

\begin{lemma}\label{lem:sum}
In the situation of Lemma~\ref{lem:roots},
\[
 \sum_{j=1}^4\frac{|\sin2\theta_j|}{|g_p'(\theta_j)|}
 =\sum_{j=1}^4\frac{\sin2\theta_j}{g_p'(\theta_j)}=4 .
\]
\end{lemma}

\begin{proof}
The first equality is the statement about signs in Lemma~\ref{lem:roots}. Since
$\sin2\theta_j=(z_j^2-z_j^{-2})/(2i)$, \eqref{eq:pprime} gives
\[
 \frac{\sin2\theta_j}{g_p'(\theta_j)}=\frac{2\,(z_j^3-z_j^{-1})}{P'(z_j)} .
\]
For a monic polynomial $P$ of degree $4$ with distinct roots $z_j$, Lagrange interpolation of $z^3$
gives $\sum_jz_j^3/P'(z_j)=1$. The partial fraction expansion
$1/P(z)=\sum_j1/\big(P'(z_j)(z-z_j)\big)$ at $z=0$, with $P(0)=1$, gives
$\sum_j1/\big(z_jP'(z_j)\big)=-1$. The sum is therefore $2\,(1-(-1))=4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
Parametrise the points of the lines by
\[
 X(\theta,s)=r_\theta\,e_\theta+s\,e'_\theta,\qquad 0<\theta<2\pi,\ \ |s|<2 ,
\]
where $s$ is arclength along $\ell_\theta$. Every point of $\ell_\theta\cap Q$ is of this form.
Since $\partial_sX=e'_\theta$ and
$\partial_\theta X=(r'_\theta-s)\,e_\theta+r_\theta\,e'_\theta$, the Jacobian of $X$ is
\[
 JX(\theta,s)=|s-r'_\theta| .
\]
If $X(\theta,s)=p$, then $g_p(\theta)=0$, $s=p\cdot e'_\theta$, and
$g_p'(\theta)=p\cdot e'_\theta-r'_\theta=s-r'_\theta$; so $JX(\theta,s)=|g_p'(\theta)|$, and the
preimages of $p$ correspond to the zeros of $g_p$.

The map $X$ is smooth and Lipschitz, so the area formula \cite[Section~3.3]{EG} applies: for every
measurable $G\ge0$,
\[
 \int_0^{2\pi}\!\!\int_{-2}^{2}G(\theta,s)\,JX(\theta,s)\,\dd s\,\dd\theta
 =\int_{\RR^2}\ \sum_{(\theta,s)\in X^{-1}(p)}G(\theta,s)\ \dd p .
\]
Take $G(\theta,s)=q(\theta)\,c_\theta\,W(X(\theta,s))/JX(\theta,s)$ where $X(\theta,s)\in Q$ and
$JX(\theta,s)\ne0$, and $G=0$ elsewhere. The set $\{JX=0\}=\{s=r'_\theta\}$ has measure zero, so the
left side is
\[
 \int_0^{2\pi}q(\theta)\,c_\theta\int_{\{s\,:\,X(\theta,s)\in Q\}}W(X(\theta,s))\,\dd s\,\dd\theta
 =\int_0^{2\pi}q(\theta)\,L_W(\ell_\theta)\,\dd\theta .
\]
On the right side the boundary of $Q$ has measure zero, and for an interior point $p$ of $Q$
Lemmas~\ref{lem:roots} and~\ref{lem:sum} give
\[
 \sum_{(\theta,s)\in X^{-1}(p)}G(\theta,s)
 =W(p)\sum_{j=1}^4\frac{q(\theta_j)\,c_{\theta_j}}{|g_p'(\theta_j)|}
 =\frac{W(p)}4\sum_{j=1}^4\frac{|\sin2\theta_j|}{|g_p'(\theta_j)|}=W(p) .
\]
This proves \eqref{eq:identity}. If $W$ is admissible, the right side of \eqref{eq:identity} is at
most $\int_0^{2\pi}q$. The function $q$ has period $\pi/2$ and $q(\tfrac\pi2-\theta)=q(\theta)$,
and $\sin2\theta=(\sin\theta+\cos\theta)^2-1$, so
\[
 \int_0^{2\pi}q(\theta)\,\dd\theta
 =2\int_0^{\pi/4}\Big(\sin\theta+\cos\theta-\frac1{\sin\theta+\cos\theta}\Big)\dd\theta
 =2-\sqrt2\,\log(1+\sqrt2) . \qedhere
\]
\end{proof}

\begin{remark}[Geometry of the family]\label{rem:geometry}
The line $\ell_\theta$ meets the two diagonals of $Q$ in the points
$\tfrac12(\cos\theta-\sin\theta)(1,1)$ and $\tfrac12(\cos\theta+\sin\theta)(-1,1)$, which are at
distance $1$ from each other. So the lines $\ell_\theta$ are the lines that carry a segment of
length $1$ with its endpoints on the two diagonals; they are the tangents of an astroid with its
cusps on the diagonals at distance $1$ from the centre. The astroid touches $Q$ at the four
midpoints of the edges and has no point in the interior of $Q$ (Figure~\ref{fig:dual}, left), which
is the content of
$g_p'(\theta_j)\ne0$ in Lemma~\ref{lem:roots}. The factor $|\sin2\theta|$ in $q$ is the length of
the chord that $\ell_\theta$ cuts from the circle inscribed in $Q$.
\end{remark}

\begin{remark}[What a primal witness has to do]\label{rem:gap}
By \eqref{eq:identity}, every admissible $W$ satisfies
\[
 U-\int_QW=\int_0^{2\pi}q(\theta)\,\big(1-L_W(\ell_\theta)\big)\,\dd\theta .
\]
So $\int_QW$ is close to $U$ exactly if the loads of the lines $\ell_\theta$ are close to $1$ on
average, and $\int_QW=U$ exactly if $L_W(\ell_\theta)=1$ for almost every $\theta$.
\end{remark}

\begin{remark}[The dual witness is not a piercing family]\label{rem:rounding}
The measure of Theorem~\ref{thm:dual} is the continuous analogue of a fractional piercing of total
weight $Un$. Give the lines $\ell_\theta$ the weight $n\,q(\theta)\,\dd\theta$. A cell of side $1/n$
around an interior point $p$ is pierced by the lines with $|g_p(\theta)|<c_\theta/(2n)$, which for
large $n$ and $p$ away from the midpoints of the edges are four short intervals of $\theta$ of total
weight about $\sum_j\omega_j(p)=1$, where
$\omega_j(p)=q(\theta_j)c_{\theta_j}/|g_p'(\theta_j)|$ are the four terms of Lemma~\ref{lem:sum}
divided by $4$. Each share $\omega_j(p)$ is less than $1$; at the centre all four are $\tfrac14$.
Rounding this to whole lines fails. If one takes $N$ of the lines $\ell_\theta$ at equal steps
of the weight $q(\theta)\,\dd\theta$, then for $n=400$ and $N=301\approx Un$ each cell is pierced
$1.00$ times on average but $29.8\%$ of the cells are not pierced; for $N=n$ this fraction is
$17.0\%$, and all cells are pierced only when $N$ is about $3n$ (script \code{round\_dual.py}).
These numbers agree to three digits with the assumption that the four directions through a point
pierce cells independently, which predicts the fraction
$\int_Q\prod_j\big(1-\min(1,\tfrac{N}{Un}\,\omega_j(p))\big)\,\dd p$. So the dual witness does not lead
to a family of fewer than $n-1$ lines, and the gap between $\Gamma n$ and the conjectured value
$n-1$ of $p_n$ is the gap between fractional and integral piercing, about which neither witness
says anything.
\end{remark}

\section{The primal witness}\label{sec:primal}

\subsection{Definition}
Let $\kappa=1.15410559\ldots$ and $\nu=0.99863165\ldots$ be the two dyadic rationals given
exactly in Appendix~\ref{sec:coeffs}. For $0\le x,y\le\tfrac12$ put $\xi=1-2x$, $\eta=1-2y$ and
\[
 \Phi(x,y)=4\kappa\,\xi\eta-(\xi+\eta-1)^2 .
\]
The set $\{\Phi=0\}$ is an arc of a hyperbola from the midpoint $(\tfrac12,0)$ of the right edge to
the midpoint $(0,\tfrac12)$ of the top edge, tangent to both edges there, and $\Phi>0$ on the side of
the centre. On the triangle $T=\{(a,b):0\le b\le a\le\tfrac12\}$ let
\[
 P(a,b)=\sum_{i+j+m=10}c_{ijm}\,\frac{10!}{i!\,j!\,m!}\,\zeta_0^{\,i}\zeta_1^{\,j}\zeta_2^{\,m},
 \qquad \zeta_0=1-2a,\ \ \zeta_1=2(a-b),\ \ \zeta_2=2b ,
\]
where $\zeta_0,\zeta_1,\zeta_2$ are the barycentric coordinates of $T$ and the $66$ coefficients
$c_{ijm}=C_{ijm}/2^{30}$ are given by the integers $C_{ijm}$ of Table~\ref{tab:coeffs} in the
appendix. The primal witness is
\begin{equation}\label{eq:wstar}
 \Wstar(x,y)=\frac{2\nu}{\pi}\,\frac{\mathbf 1[\Phi(|x|,|y|)>0]}{\sqrt{\Phi(|x|,|y|)}}
 +P\big(\max(|x|,|y|),\min(|x|,|y|)\big),\qquad (x,y)\in Q .
\end{equation}
It is invariant under the eight symmetries of the square. The second term is continuous on $Q$ and
is a polynomial on each of the eight triangles into which the axes and the diagonals cut $Q$. The
first term is unbounded along the four arcs, in particular at the midpoints of the edges, and is
integrable. On the arcs themselves $\Wstar=P$. Figure~\ref{fig:primal} shows $\Wstar$ on $Q$ and
along three segments.

\begin{theorem}\label{thm:witness}
\begin{enumerate}
\item[(i)] $\Wstar\ge0$ on $Q$.
\item[(ii)] $L_{\Wstar}(\ell)\le1$ for every line $\ell$.
\item[(iii)] $\int_Q\Wstar\ge0.7535453604>U-4.2\cdot10^{-6}$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:primal} is a restatement. The proof occupies the rest of the paper: this section
reduces (ii) to an inequality for a function of two variables, Section~\ref{sec:closed} gives that
function and the integral in (iii) in closed form, and Section~\ref{sec:computation} describes the
computation that proves (i), (ii) and (iii).

\begin{remark}[Why this form]\label{rem:form}
By Remark~\ref{rem:gap} a good witness needs load close to $1$ on the lines $\ell_\theta$. As
$\theta\to0$ the chord of $\ell_\theta$ tends to the right half of the top edge. For a continuous
symmetric function the loads of these chords tend to the load of half an edge, which is at most
$\tfrac12$ because the whole edge has load at most $1$. So a function that is continuous up to the
boundary cannot have $\int_QW=U$, and a witness that comes close to $U$ has to be large near the
midpoints of the edges. Near the midpoint
of the top edge, with $x$ along the edge and $d$ the distance from it, $\Phi\approx8\kappa d-4x^2$,
so the first term of \eqref{eq:wstar} is about $\nu/\big(\pi\sqrt{2\kappa d-x^2}\big)$, and a line
parallel to the edge at a small distance $d$ picks up about
$\nu\int\dd x/\big(\pi\sqrt{2\kappa d-x^2}\big)=\nu$ from it, however small $d$ is.
The value of $\kappa$ agrees to $15$ digits with $2/U-\tfrac32$, which a local analysis at the
midpoints suggests; the polynomial $P$ and the factor $\nu$ were found by linear programming. None
of this is used in the proof, which only reads the $68$ numbers $\kappa$, $\nu$, $C_{ijm}$.
\end{remark}

\subsection{Reduction of \textup{(ii)}}\label{sec:reduction}
By symmetry it is enough to consider the lines $y=h-kx$ with $0\le k\le1$ and $h\ge0$: exchange $x$
and $y$ to make the slope at most $1$ in absolute value, reflect $x$ to fix its sign, and reflect in
the centre to make $h\ge0$. On such a line $\dd\gamma=(1+k)\,\dd x$, so the load is
\[
 f(k,h)=(1+k)\int\Wstar(x,h-kx)\,\dd x
\]
over the $x$ with $(x,h-kx)\in Q$. In Section~\ref{sec:closed} we divide the set of $(k,h)$ with
$0<k<1$ and $0<h<(1+k)/2$ into five open cells and a set of measure zero, and in
Section~\ref{sec:computation} we prove $f\le1$ on the cells. This is enough:

\begin{lemma}\label{lem:fatou}
If $\Wstar\ge0$ on $Q$ and $L_{\Wstar}(\ell)\le1$ for all lines in a dense subset of the set of lines
that meet the interior of $Q$, then $L_{\Wstar}(\ell)\le1$ for every line.
\end{lemma}

\begin{proof}
The function $\Wstar$ is lower semicontinuous on $Q$: the second term of \eqref{eq:wstar} is
continuous, and the first is nonnegative, continuous on the open set where $\Phi(|x|,|y|)>0$, and
$0$ elsewhere. Let $\ell$ be a line whose chord $\ell\cap Q=[A,B]$ meets the interior of $Q$, and let
$\ell_m$ be lines of the dense set with chords $[A_m,B_m]\to[A,B]$. With
$p_m(\tau)=(1-\tau)A_m+\tau B_m$ and $p(\tau)=(1-\tau)A+\tau B$,
\[
 L_{\Wstar}(\ell_m)=\gamma([A_m,B_m])\int_0^1\Wstar(p_m(\tau))\,\dd\tau ,
\]
$\gamma([A_m,B_m])\to\gamma([A,B])$, and $\liminf_m\Wstar(p_m(\tau))\ge\Wstar(p(\tau))$ for every
$\tau$. By Fatou's lemma $L_{\Wstar}(\ell)\le\liminf_mL_{\Wstar}(\ell_m)\le1$. A line that meets $Q$
only in an edge is a limit of parallel lines through the interior, and the same argument applies. A
line that meets $Q$ in one point has load $0$.
\end{proof}

\section{The loads in closed form}\label{sec:closed}

\subsection{Cells}
Let $0<k<1$ and $0<h<(1+k)/2$. The line $y=h-kx$ meets, in this order, the line $y=-x$ at
$x_-=-h/(1-k)$, the $y$-axis at $x=0$, the line $y=x$ at $x_+=h/(1+k)$, and the $x$-axis at
$x_0=h/k$. Its chord in $Q$ always ends on the right edge. It starts on the left edge if
$h<(1-k)/2$ and otherwise on the top edge, at $x_L=(h-\tfrac12)/k$. Three straight lines in the
$(k,h)$-plane decide which of these points lie in $Q$: on $h=(1-k)/2$ the line passes through the
corner $(-\tfrac12,\tfrac12)$, on $h=k/2$ through the midpoint $(\tfrac12,0)$, and on $h=\tfrac12$
through the midpoint $(0,\tfrac12)$. They cut out the five cells of Table~\ref{tab:cells}.

\begin{table}[t]
\centering
\begin{tabular}{@{}clll@{}}
\toprule
cell & condition & chord starts on & pieces of the first term\\
\midrule
A & $h<k/2$,\ \ $h<(1-k)/2$ & left edge & TL, TR$_2$, BR\\
B & $(1-k)/2<h<k/2$ & top edge & TL, TR$_2$, BR\\
C & $k/2<h<(1-k)/2$ & left edge & TL, TR$_1$\\
D & $\max\big(k/2,(1-k)/2\big)<h<\tfrac12$ & top edge & TL, TR$_1$\\
E & $\tfrac12<h<(1+k)/2$ & top edge, $x_L>0$ & T\\
\bottomrule
\end{tabular}
\medskip
\caption{The five cells of lines $y=h-kx$. The pieces are explained in Section~\ref{sec:firstterm}.}
\label{tab:cells}
\end{table}

\subsection{The polynomial term}
The points $x_-$, $0$, $x_+$, $x_0$ that lie inside the projection of the chord divide it into
intervals. On each interval the second term of \eqref{eq:wstar} is $P$ evaluated at
\begin{align*}
 &(-x,y)\ \text{ for }x<x_-,\qquad (y,-x)\ \text{ for }x_-<x<0,\qquad (y,x)\ \text{ for }0<x<x_+,\\
 &(x,y)\ \text{ for }x_+<x<x_0,\qquad (x,-y)\ \text{ for }x>x_0 ,
\end{align*}
with $y=h-kx$. Both arguments are affine in $x$, so the integrand is a polynomial of degree at most
$10$ in $x$, and the Gauss--Legendre rule with six nodes on the interval is exact.

\subsection{The first term}\label{sec:firstterm}

\begin{lemma}\label{lem:convex}
For $\kappa>1$ the set $\{\Phi>0\}\cap[0,\tfrac12]^2$ is convex, and $\Phi\le0$ on the two edges of
$Q$ that bound $[0,\tfrac12]^2$.
\end{lemma}

\begin{proof}
With $u=(\xi+\eta)/\sqrt2$ and $v=(\xi-\eta)/\sqrt2$,
\[
 \Phi=2(\kappa-1)(u-u_c)^2-2\kappa v^2-\frac{\kappa}{\kappa-1},\qquad
 u_c=-\frac1{\sqrt2\,(\kappa-1)}<0 .
\]
On the quarter $\xi,\eta\ge0$ we have $u\ge0>u_c$, so $\Phi>0$ exactly if
$u-u_c>\big((2\kappa v^2+\kappa/(\kappa-1))/(2(\kappa-1))\big)^{1/2}$, which is the region above the
graph of a convex function of $v$. On $\xi=0$ we have $\Phi=-(\eta-1)^2\le0$, and likewise on
$\eta=0$.
\end{proof}

Follow the line inside one quarter of $Q$, starting at a point on an axis, and let $t\ge0$ be the
distance in $x$ from that point. Along the line $\Phi$ is a quadratic polynomial,
\[
 \Phi=\phi(t)=\gamma+\beta t-\alpha t^2 ,
\]
with the coefficients of Table~\ref{tab:quadratic}. For $0<h<\tfrac12$ the starting point $(0,h)$
lies in $\{\Phi>0\}$, and so does $(x_0,0)$ for $0<x_0<\tfrac12$. By Lemma~\ref{lem:convex} the part
of the chord in a quarter meets $\{\Phi>0\}$ in an interval. If the chord leaves the quarter through
an edge of $Q$, this is the interval from the starting point to the first positive root $t_1$ of
$\phi$ (pieces TL, TR$_1$, BR). If the chord runs from $(0,h)$ to $(x_0,0)$, it is the whole piece
(TR$_2$, of length $x_0$ in $x$). In cell E the chord stays in one quarter and $\Phi\le0$ at both
of its ends (piece T).

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
piece & start, direction & $\gamma$ & $\alpha$ and $\beta$\\
\midrule
TL & $(0,h)$, left & $\eta_h(4\kappa-\eta_h)$ &
 $\alpha=4(1+k)^2-16\kappa k$,\ \ $\beta=-8\kappa\eta_h-8\kappa k+4\eta_h(1+k)$\\[2pt]
TR & $(0,h)$, right & $\eta_h(4\kappa-\eta_h)$ &
 $\alpha=4(1-k)^2+16\kappa k$,\ \ $\beta=-8\kappa\eta_h+8\kappa k+4\eta_h(1-k)$\\[2pt]
BR & $(x_0,0)$, right & $\xi_0(4\kappa-\xi_0)$ &
 $\alpha=4(1+k)^2-16\kappa k$,\ \ $\beta=-8\kappa-8\kappa k\xi_0+4\xi_0(1+k)$\\
\bottomrule
\end{tabular}
\medskip
\caption{The quadratic $\phi(t)=\gamma+\beta t-\alpha t^2$ on the three pieces; $\eta_h=1-2h$ and
$\xi_0=1-2x_0$.}
\label{tab:quadratic}
\end{table}

\begin{lemma}\label{lem:integrals}
Let $\phi(t)=\gamma+\beta t-\alpha t^2$ with $\gamma>0$, and let
$\psi(z)=\sum_{n\ge0}(-z)^n/(2n+1)$, that is, $\psi(z)=\atan(\sqrt z)/\sqrt z$ for $z>0$ and
$\psi(z)=\atanh(\sqrt{-z})/\sqrt{-z}$ for $-1<z<0$.
\begin{enumerate}
\item[(a)] If $t_1$ is the first positive root of $\phi$ and $z=4\alpha\gamma/\beta^2$, then
\[
 \int_0^{t_1}\frac{\dd t}{\sqrt{\phi(t)}}=
 \begin{cases}
  \dfrac{2\sqrt\gamma}{-\beta}\,\psi(z) & \text{if }\beta<0\text{ and }z>-1,\\[9pt]
  \dfrac{\pi}{\sqrt\alpha}-\dfrac{2\sqrt\gamma}{\beta}\,\psi(z) & \text{if }\beta>0\text{ and }\alpha>0,\\[9pt]
  \dfrac1{\sqrt\alpha}\Big(\dfrac\pi2+\atan\dfrac{\beta}{2\sqrt{\alpha\gamma}}\Big) & \text{if }\alpha>0 .
 \end{cases}
\]
\item[(b)] If $\alpha>0$, $\phi>0$ on $[0,L]$ and $S=\sqrt{\phi(0)}+\sqrt{\phi(L)}$, then
\[
 \int_0^{L}\frac{\dd t}{\sqrt{\phi(t)}}=\frac2{\sqrt\alpha}\atan\frac{\sqrt\alpha\,L}{S}
 =\frac{2L}{S}\,\psi\Big(\frac{\alpha L^2}{S^2}\Big) .
\]
\item[(c)] If $\alpha>0$, the integral of $\phi^{-1/2}$ over the interval where $\phi>0$ is
$\pi/\sqrt\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\alpha>0$ an antiderivative of $\phi^{-1/2}$ is $\vartheta(t)/\sqrt\alpha$, where
$\sin\vartheta=(2\alpha t-\beta)/R$, $\cos\vartheta=2\sqrt{\alpha\phi(t)}/R$ and
$R=\sqrt{\beta^2+4\alpha\gamma}$. In (c), $\vartheta$ runs from $-\tfrac\pi2$ to $\tfrac\pi2$. In
(a), it runs from $-\atan\big(\beta/(2\sqrt{\alpha\gamma})\big)$ to $\tfrac\pi2$, which is the third
form; the first two follow from $\atan s+\atan(1/s)=\pm\tfrac\pi2$. For $\alpha\le0$ and $\beta<0$
both sides of the first form are analytic in $\alpha$ on $\{\beta^2+4\alpha\gamma>0\}$, so it
continues to hold. In (b),
$\tan\tfrac12\big(\vartheta(L)-\vartheta(0)\big)
=\big(\sin\vartheta(L)-\sin\vartheta(0)\big)/\big(\cos\vartheta(L)+\cos\vartheta(0)\big)
=\sqrt\alpha\,L/S$.
\end{proof}

All forms in (a) are unchanged when $\beta$ and $\sqrt\gamma$ are divided by the same positive
number. On the pieces TL and BR one has $\beta<0$, and on TR one has $\alpha>0$.
So on the cells A--D
\begin{equation}\label{eq:load}
 f(k,h)=(1+k)\Big[\ \sum_{\text{intervals}}\int P\,\dd x
 +\frac{2\nu}\pi\big(I_{\mathrm{TL}}+I_{\mathrm{TR}}+I_{\mathrm{BR}}\big)\Big],
\end{equation}
where $I_{\mathrm{TL}}$ and $I_{\mathrm{BR}}$ are given by (a), $I_{\mathrm{TR}}$ by (a) on C and D
and by (b) with $L=x_0$ on A and B, and $I_{\mathrm{BR}}=0$ on C and D.

On cell E, with $t=x-x_L$, one finds $\Phi=-4x_L^2+\beta_Et-\alpha_{\mathrm{TR}}t^2$ with
$\beta_E=8\kappa k(1-2x_L)-8x_L(1-k)$ and $\alpha_{\mathrm{TR}}=4(1-k)^2+16\kappa k$ as in
Table~\ref{tab:quadratic}. By (c) the first term contributes to the load at most
\begin{equation}\label{eq:cellE}
 (1+k)\,\frac{2\nu}{\pi}\cdot\frac{\pi}{\sqrt{\alpha_{\mathrm{TR}}}}
 =\frac{\nu\,(1+k)}{\sqrt{1+(4\kappa-2)k+k^2}} ,
\end{equation}
and nothing at all if this quadratic has no real root, that is, if
$\beta_E^2<16\,\alpha_{\mathrm{TR}}\,x_L^2$.

\subsection{The integral of \texorpdfstring{$\Wstar$}{W*}}

\begin{lemma}\label{lem:mass}
$\int_QP\big(\max(|x|,|y|),\min(|x|,|y|)\big)\,\dd x\,\dd y$ is the mean of the $66$ coefficients
$c_{ijm}$, and
\[
 \int_Q\frac2\pi\,\frac{\mathbf 1[\Phi>0]}{\sqrt\Phi}\,\dd x\,\dd y
 =1-\frac4\pi\Big[\Big(\frac12+\frac{2\kappa}{\varkappa^2-1}\Big)\atan(\varkappa t_*)
 -\frac{2\kappa\varkappa}{\varkappa^2-1}\atan(t_*)\Big],
\]
where $\Phi$ stands for $\Phi(|x|,|y|)$, $\varkappa=2\kappa-1$ and $t_*=(4\kappa-1)^{-1/2}$.
\end{lemma}

\begin{proof}
The $66$ functions $\frac{10!}{i!j!m!}\zeta_0^i\zeta_1^j\zeta_2^m$ have the same integral over $T$
and their sum is $1$, so each has integral $\operatorname{area}(T)/66$; $Q$ consists of eight
copies of $T$ of area $\tfrac18$. For the first term consider the horizontal line at distance $d$
from the top edge. Its two halves are pieces TL and TR with $k=0$, $h=\tfrac12-d$: $\alpha=4$,
$\beta=-8d(2\kappa-1)$, $\gamma=4d(2\kappa-d)$. By Lemma~\ref{lem:integrals}(a) the load of the
first term with $\nu=1$ on this line is $1-\tfrac2\pi\atan\big(\varkappa\sqrt{d/(2\kappa-d)}\big)$.
Integrating over $0<d<\tfrac12$ and doubling gives
$1-\tfrac4\pi\int_0^{1/2}\atan\big(\varkappa\sqrt{d/(2\kappa-d)}\big)\,\dd d$. With
$t=\sqrt{d/(2\kappa-d)}$, that is $d=2\kappa t^2/(1+t^2)$, integration by parts and
$\frac{t^2}{(1+t^2)(1+\varkappa^2t^2)}=\frac1{\varkappa^2-1}\big(\frac1{1+t^2}-\frac1{1+\varkappa^2t^2}\big)$
give the antiderivative
\[
 d\,\atan(\varkappa t)-\frac{2\kappa\varkappa}{\varkappa^2-1}\Big(\atan t-\frac{\atan(\varkappa t)}{\varkappa}\Big),
\]
which vanishes at $d=0$ and is evaluated at $d=\tfrac12$, $t=t_*$.
\end{proof}

\section{The computation}\label{sec:computation}

\subsection{Charts}
The function $f$ of \eqref{eq:load} is not twice differentiable up to the boundary of the cells. On
lines through the midpoint of an edge the first term produces a square root: $\sqrt{\tfrac12-h}$ at
$h=\tfrac12$ and $\sqrt{1-2h/k}$ at $h=k/2$. At $(k,h)=(0,\tfrac12)$, the top edge, $f$ depends on
$d_0/k^2$ and on $d_0/k=-x_L$, where $d_0=\tfrac12-h$; at $(1,0)$, a diagonal, it depends on
$h/(1-k)=-x_-$; and at $(1,\tfrac12)$ both square roots vanish. The eight charts of
Table~\ref{tab:charts} remove this. In each chart, $f$ is a composition of polynomials, quotients,
square roots, $\atan$ and $\psi$ in the two chart coordinates, up to and including the boundary of
the chart. This is the reason for the choice of charts and not an assumption of the proof: the
arithmetic of Section~\ref{sec:intervals} detects every division by an interval containing $0$ and
every square root or $\psi$ outside its domain, and such a box is never accepted.

\begin{table}[t]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
chart & covers & coordinates & line\\
\midrule
A1 & A, $k\le\tfrac34$ & $k\in[0,\tfrac34]$, $w\in[0,1]$ & $h=k(1-w^2)/2$\\
A2 & A, $k\ge\tfrac34$ & $k\in[\tfrac34,1]$, $\chi\in[0,\tfrac12]$ & $h=\chi(1-k)$\\
B1 & B, $h\le0.42$ & $k\in[\tfrac12,1]$, $w\in[0,1]$ & $h=k(1-w^2)/2$\\
B2 & B, $h\ge0.41$ & $s\in[0,0.3]$, $\omega\in[0,1.4143]$ & $h=\tfrac12-s^2$,\ $k=(1-2s^2)/(1-s^2\omega^2)$\\
C & C & $s\in[0,0.7072]$, $\mu\in[0,1]$ & $h=\tfrac12-s^2$,\ $k=2s^2\mu$\\
D1 & D, $d_0\le k^2$ & $k\in[0,1]$, $\sigma\in[0,1]$ & $h=\tfrac12-\sigma^2k^2$\\
D2 & D, $d_0\ge k^2$ & $\tau\in[0,1]$, $\lambda\in[0,\tfrac12]$ & $k=\lambda\tau^2$,\ $h=\tfrac12-\lambda^2\tau^2$\\
E & E & $k\in[0,1]$, $x_L\in[0,\tfrac12]$ & $h=\tfrac12+kx_L$\\
\bottomrule
\end{tabular}
\medskip
\caption{The eight charts. In A1 and B1, $x_0=(1-w^2)/2$ and $\sqrt{\Phi(x_0,0)}=w\sqrt{4\kappa-w^2}$;
in A2, $x_-=-\chi$; in B2, $w=s\omega$; in D1, $x_L=-\sigma^2k$; in D2, $x_L=-\lambda$.}
\label{tab:charts}
\end{table}

The charts cover the cells. A point of A with $k\le\tfrac34$ is the image of
$(k,\sqrt{1-2h/k})$. A point of B has $s=\sqrt{\tfrac12-h}\le1/\sqrt2$ and
$w=\sqrt{1-2h/k}\le\sqrt2\,s$, because $k\le1$. A point of C has $\mu=k/(2d_0)<1$. A point of D has
$\sigma=\sqrt{d_0}/k\le1$, or $(\tau,\lambda)=(k/\sqrt{d_0},d_0/k)$ with $\tau\le1$ and
$\lambda<\tfrac12$. In the charts C, D1 and D2 the quantities $\beta$ and $\sqrt\gamma$ of the pieces
TL and TR are used divided by $s$, $k$ and $\lambda\tau$ respectively, which the remark after
Lemma~\ref{lem:integrals} allows; for example in D1,
$\beta_{\mathrm{TR}}/k=8\kappa-16\kappa\sigma^2k+8\sigma^2k(1-k)$ and
$\sqrt\gamma/k=\sigma\sqrt{8\kappa-4\sigma^2k^2}$.

The image of a chart may be larger than its part of the cell. On the part outside, the formula is
the analytic continuation of the formula of the cell and is not a load; a bound for it there is not
needed and does no harm. Boxes whose image lies entirely outside are discarded.

\subsection{Interval arithmetic}\label{sec:intervals}
All numbers are closed intervals whose ends are IEEE-754 double precision numbers. After every
operation $+$, $-$, $\times$, $\div$, $\sqrt{\ }$ the lower end is moved down and the upper end up by
one floating-point number. Since these five operations are correctly rounded, the result contains
the exact one. No library function is used for $\atan$, $\atanh$ or $\psi$:
\begin{itemize}
\item $\atan x=8\atan x_3$, where $x_3$ is obtained by three steps $x\mapsto x/(1+\sqrt{1+x^2})$,
so that $|x_3|<0.2$, followed by $12$ terms of the Taylor series with remainder at most
$|x_3|^{25}/25$;
\item $\atanh x=16\atanh x_4$ for $0\le x\le0.975$, with four steps $x\mapsto x/(1+\sqrt{1-x^2})$ and
$12$ terms;
\item $\psi$, $\psi'$, $\psi''$ at a point: $32$ terms of the power series for $|z|\le\tfrac14$;
otherwise $\psi$ from $\atan$ or $\atanh$, $\psi'=\big(1/(1+z)-\psi\big)/(2z)$ and
$\psi''=-\big(1/(1+z)^2+3\psi'\big)/(2z)$. On an interval: since
$\psi(z)=\int_0^1\dd s/(1+zs^2)$, the functions $\psi$ and $\psi''$ are decreasing and $\psi'$ is
increasing on $(-1,\infty)$, so the values at the two ends enclose the range. The program requires
$z>-0.9$.
\end{itemize}
The number $\pi$ is enclosed by the two doubles next to it. An operation outside its domain returns
$[-\infty,+\infty]$, so that the box is bisected and never accepted.

\emph{The polynomial.} The program needs enclosures of $P$ and of its first and second partial
derivatives on a box. The Bernstein coefficients of the derivatives are differences of the
$c_{ijm}$ multiplied by $20$ and by $18$; they are computed as integers and are exactly
representable. Each basis function is enclosed by interval powers and products, and the sum is
widened by a bound for the rounding error of the dot product.

\emph{Derivatives.} Every quantity carries its value, its two first and its three second partial
derivatives in the chart coordinates $(u,v)$, each as an interval (forward automatic
differentiation).

\emph{The bound on a box} with centre $c$ and half-widths $(\epsilon_u,\epsilon_v)$ is
\[
 f\ \le\ f(c)+|f_u(c)|\,\epsilon_u+|f_v(c)|\,\epsilon_v
 +\tfrac12|f_{uu}|\,\epsilon_u^2+|f_{uv}|\,\epsilon_u\epsilon_v+\tfrac12|f_{vv}|\,\epsilon_v^2 ,
\]
where $f(c)$, $f_u(c)$, $f_v(c)$ are enclosed at the point $c$ and the second derivatives on the
whole box. The program takes the smaller of this, the corresponding first order bound, and the
direct enclosure of $f$ on the box. A box is accepted if the bound is at most $1$ and is otherwise
bisected in the coordinate that contributes more. Each chart starts from a grid of $8\times8$ boxes.
On chart E the program uses \eqref{eq:cellE} for the first term on every box on which
$\beta_E^2<16\,\alpha_{\mathrm{TR}}x_L^2$ cannot be shown.

\subsection{Result for the lines}
Table~\ref{tab:run} shows the run. No box was left unproved on any chart, which proves $f\le1$ on
the five cells and, with Lemma~\ref{lem:fatou} and (i), part (ii) of Theorem~\ref{thm:witness}.

\begin{table}[t]
\centering
\begin{tabular}{@{}lrrrcc@{}}
\toprule
chart & accepted & discarded & not proved & $1-{}$largest accepted bound & smallest box\\
\midrule
A1 & 65{,}946 & 1{,}055 & 0 & $1.3\cdot10^{-10}$ & $9.2\cdot10^{-5}$\\
A2 & 59{,}193 & 0 & 0 & $2.8\cdot10^{-10}$ & $7.6\cdot10^{-6}$\\
B1 & 282{,}428 & 1{,}017 & 0 & $1.5\cdot10^{-11}$ & $1.2\cdot10^{-4}$\\
B2 & 705 & 0 & 0 & $7.1\cdot10^{-7}$ & $1.2\cdot10^{-3}$\\
C & 4{,}154 & 138 & 0 & $5.3\cdot10^{-7}$ & $6.9\cdot10^{-4}$\\
D1 & 89{,}979 & 394 & 0 & $2.4\cdot10^{-10}$ & $2.4\cdot10^{-4}$\\
D2 & 6{,}386 & 0 & 0 & $3.5\cdot10^{-9}$ & $3.1\cdot10^{-5}$\\
E & 1{,}428 & 0 & 0 & $1.2\cdot10^{-5}$ & $3.9\cdot10^{-3}$\\
\midrule
all & 510{,}219 & 2{,}604 & 0 & &\\
\bottomrule
\end{tabular}
\medskip
\caption{The verification of $f\le1$. ``Discarded'' boxes lie outside the chart's part of its cell.
``Smallest box'' is the shorter side of the smallest accepted box.}
\label{tab:run}
\end{table}

The column ``$1-{}$largest accepted bound'' describes the bounds, not the loads: the bisection stops
as soon as a bound is at most $1$. The loads themselves stay below $1-1.1\cdot10^{-6}$ on all lines
that we sampled. Most of the work is spent near the lines of the dual witness, which in these
coordinates are the lines $h=(1-k^2)/(2\sqrt{1+k^2})$ and lie in charts D1 and B1; there $1-f$ is
between $1.3\cdot10^{-6}$ and $5\cdot10^{-6}$ for most $k$ (it is larger near $k=1/\sqrt3$ and as
$k\to0$), as Remark~\ref{rem:gap} requires of a witness this close to $U$.

\subsection{Positivity}
By symmetry it is enough to prove $\Wstar\ge0$ on the triangle $T$, which we parametrise by
$b=a\tau$ with $(a,\tau)\in[0,\tfrac12]\times[0,1]$. On a box of $(a,\tau)$:
\begin{itemize}
\item if $\Phi\le0$ on the box, then $\Wstar=P$, and the second order bound of
Section~\ref{sec:intervals} is used from below;
\item if $\Phi>0$ on the box, then $\Wstar=(2\nu/\pi)\Phi^{-1/2}+P$ is twice continuously
differentiable, and the same bound is used;
\item if the box meets the arc: at its points with $\Phi>0$,
$\Wstar\ge(2\nu/\pi)(\max\Phi)^{-1/2}+\min P$; at its points with $\Phi\le0$,
$\Wstar=P\ge P+\lambda\Phi$ for any $\lambda\ge0$, and $P+\lambda\Phi$ is a polynomial that is bounded
from below as before.
\end{itemize}
The run accepts $2{,}507$ boxes and leaves none unproved; the smallest lower bound is
$1.97\cdot10^{-9}$. This proves (i).

\subsection{The integral}
By Lemma~\ref{lem:mass}, $\int_Q\Wstar$ is the mean of the $c_{ijm}$ plus $\nu$ times the closed
form given there. The program evaluates that closed form in ball arithmetic at $200$ bits with
Arb~\cite{Arb} and obtains a value larger than $0.74341010507$. In exact rational arithmetic,
\[
 \int_Q\Wstar\ \ge\ \frac1{66}\sum c_{ijm}+0.74341010507\,\nu\ >\ 0.7535453604 ,
\]
and $U=0.75354951\ldots$. This proves (iii).

\subsection{What the proof relies on, and how to repeat it}
The mathematics of Sections~\ref{sec:primal} and~\ref{sec:closed} can be checked by hand. Parts
(i) and (ii) of Theorem~\ref{thm:witness} then rest on a program of about $670$ lines,
\code{conic\_certify.py}, whose correctness has not been verified formally. It relies on double precision arithmetic
being correctly rounded for $+$, $-$, $\times$, $\div$, $\sqrt{\ }$, and on Arb for the six
Gauss--Legendre nodes and weights and for the closed form of Lemma~\ref{lem:mass}. The complete
verification is
\begin{center}
\code{python3 conic\_certify.py conic10\_witness.json all}
\end{center}
and takes about five minutes on four cores (Python 3.12.2, NumPy 2.3.0, python-flint 0.8.0). The
SHA-256 digests of the two files of the run reported here begin with \code{902c9244} (program) and
\code{7049a28d} (witness). Both files accompany this paper. The program needs only NumPy and
python-flint. It writes $b$ for the intercept $h$, \code{l0}, \code{l1}, \code{l2} for
$\zeta_0,\zeta_1,\zeta_2$ and $T$ for the bound $1$ on the loads, and the note that its comments
refer to is replaced by Sections~\ref{sec:primal}--\ref{sec:computation}.

The program was tested in ways that are not part of the proof. Its closed forms agree with a
$30$-digit numerical integration of \eqref{eq:wstar} itself, which uses no closed form, to
$2.6\cdot10^{-13}$ on eight lines per chart, including lines near the degenerate ends of the charts.
It rejects false statements: when all $c_{ijm}$ are increased by $2^{-15}$, which raises the largest
load to about $1.00004$, thousands of boxes remain unproved, and likewise for the false bound
``load at most $0.999995$'' and for coefficients decreased by $2^{-15}$ in the positivity check.

\appendix
\section{The constants of the primal witness}\label{sec:coeffs}
The two constants of Section~\ref{sec:primal} are
\[
 \kappa=2598814774560223\cdot2^{-51},\qquad \nu=1098007114925\cdot2^{-40},
\]
and the coefficients of $P$ are $c_{ijm}=C_{ijm}\cdot2^{-30}$ with the integers $C_{ijm}$ of
Table~\ref{tab:coeffs}.

\begin{table}[H]
\centering
\small
\begin{tabular}{@{}lr@{\qquad}lr@{\qquad}lr@{}}
\toprule
$(i,j,m)$ & $C_{ijm}$ & $(i,j,m)$ & $C_{ijm}$ & $(i,j,m)$ & $C_{ijm}$\\
\midrule
$(0,0,10)$ & $2147$ & $(2,1,7)$ & $1218312953$ & $(4,6,0)$ & $-5229638362$\\
$(0,1,9)$ & $17103388$ & $(2,2,6)$ & $1466412052$ & $(5,0,5)$ & $17649462128$\\
$(0,2,8)$ & $-64646118$ & $(2,3,5)$ & $-512177157$ & $(5,1,4)$ & $805123015$\\
$(0,3,7)$ & $145922677$ & $(2,4,4)$ & $-2487862709$ & $(5,2,3)$ & $-5688396811$\\
$(0,4,6)$ & $-217084384$ & $(2,5,3)$ & $-630990515$ & $(5,3,2)$ & $9529878850$\\
$(0,5,5)$ & $215870764$ & $(2,6,2)$ & $-771749224$ & $(5,4,1)$ & $4262501066$\\
$(0,6,4)$ & $-125290151$ & $(2,7,1)$ & $-564792465$ & $(5,5,0)$ & $3892326430$\\
$(0,7,3)$ & $8757402$ & $(2,8,0)$ & $-538000057$ & $(6,0,4)$ & $-12706860961$\\
$(0,8,2)$ & $59244487$ & $(3,0,7)$ & $4892650058$ & $(6,1,3)$ & $4240882895$\\
$(0,9,1)$ & $-59606327$ & $(3,1,6)$ & $94233353$ & $(6,2,2)$ & $4137508848$\\
$(0,10,0)$ & $35864251$ & $(3,2,5)$ & $-4940211492$ & $(6,3,1)$ & $-1824687047$\\
$(1,0,9)$ & $60685572$ & $(3,3,4)$ & $3511598504$ & $(6,4,0)$ & $1213458240$\\
$(1,1,8)$ & $-241878275$ & $(3,4,3)$ & $4409672722$ & $(7,0,3)$ & $3728442632$\\
$(1,2,7)$ & $293540088$ & $(3,5,2)$ & $3429877334$ & $(7,1,2)$ & $-4555066735$\\
$(1,3,6)$ & $9384567$ & $(3,6,1)$ & $3077335626$ & $(7,2,1)$ & $-2253965685$\\
$(1,4,5)$ & $1167158457$ & $(3,7,0)$ & $2590255332$ & $(7,3,0)$ & $-1901952081$\\
$(1,5,4)$ & $-376360381$ & $(4,0,6)$ & $-11415762207$ & $(8,0,2)$ & $-1033831109$\\
$(1,6,3)$ & $329693623$ & $(4,1,5)$ & $-2067176764$ & $(8,1,1)$ & $847781916$\\
$(1,7,2)$ & $-314051219$ & $(4,2,4)$ & $7070829336$ & $(8,2,0)$ & $126070813$\\
$(1,8,1)$ & $255839741$ & $(4,3,3)$ & $-9117256761$ & $(9,0,1)$ & $-380758912$\\
$(1,9,0)$ & $86856738$ & $(4,4,2)$ & $-6462409497$ & $(9,1,0)$ & $-486361563$\\
$(2,0,8)$ & $-751058638$ & $(4,5,1)$ & $-6030776762$ & $(10,0,0)$ & $-339534007$\\
\bottomrule
\end{tabular}

\medskip
\caption{The integers $C_{ijm}$; each entry is $(i,j,m)$ followed by $C_{ijm}$.}
\label{tab:coeffs}
\end{table}

\medskip
{\small\noindent\textbf{Use of AI.}
This work was carried out in discussions initiated and directed by the author with large language
models (Anthropic's Claude and OpenAI's ChatGPT). They proposed the two witnesses, wrote the
programs and drafted the text.\par}

\end{document}